\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=28mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Intersections of Independent Critical Percolation Clusters in Dimensions Seven and Higher}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Under the mean-field two-point bound, we identify the probability that independent critical bond-percolation clusters meet a common finite target in terms of its discrete Riesz capacity. For two roots at distance \(R\), the unrestricted common-site probability is of order \(R^{-4}\) in dimension seven and \(R^{-4}/\log R\) in dimension eight. The proof replaces each cluster locally by independent dyadic percolation on the same grid, and extends to any fixed number of independent clusters with comparably separated roots.
\end{abstract}

Suppose \(d>6\) and consider translation-invariant critical bond percolation on \(\mathbb Z^d\), in the nearest-neighbor or spread-out setting of Schapira~\cite{schapira}, with two-point function
\[
 \tau(x)\asymp (1+\|x\|)^{2-d}.
\]
The assumption is not proved here for nearest-neighbor percolation in dimensions seven and eight. For \(s>0\) and a nonempty finite set \(A\) define
\[
 \operatorname{Cap}_s(A)
 =\left[\inf_\mu\sum_{x,y\in A}
       (1+\|x-y\|)^{-s}\mu(x)\mu(y)\right]^{-1},
\]
where \(\mu\) varies over probability measures on \(A\). Set \(\operatorname{Cap}_s(\varnothing)=0\). Let \(C_i(x_i)\) be the cluster of \(x_i\) in the \(i\)-th independent configuration.

\begin{theorem}
Fix \(k\ge1\) and set \(s=k(d-4)\).
There is \(M>0\) such that, for any nonempty finite \(A\) and roots with \(r_i=\operatorname{dist}(x_i,A)\ge M(1+\operatorname{diam} A)\),
\[
 \Pr\!\left(A\cap\bigcap_{i=1}^k C_i(x_i)\ne\varnothing\right)
 \asymp \operatorname{Cap}_s(A)\prod_{i=1}^k r_i^{2-d}.
\]
The comparison constants are uniform over \(A\) and the roots.
\end{theorem}

\begin{proof}
Enclose \(A\) in a translated lattice cube of dyadic side \(2^j\asymp 1+\operatorname{diam} A\), with \(j\ge1\). On this cube let \(F_i\) be independent depth-\(j\) dyadic percolations of retention \(p=2^{-(d-4)}\), also independent of the clusters. For every nonempty \(B\subseteq A\), translate a point of \(B\) to the origin. Its distance to \(x_i\) is between \(r_i\) and \(r_i+\operatorname{diam}A\); with \(M\) sufficiently large, Schapira's estimate~\cite[Eq.~(6)]{schapira} applies. The dyadic hitting law of Bai, Chen and Peres~\cite[Eq.~(1.3)]{bcp} gives
\[
 \Pr(C_i(x_i)\cap B\ne\varnothing)
 \asymp r_i^{2-d}\operatorname{Cap}_{d-4}(B)
 \asymp r_i^{2-d} 2^{j(d-4)}\Pr(F_i\cap B\ne\varnothing).
\]
For empty \(B\) both probabilities are zero. Condition on all other random sets, keeping their intersection with \(A\) as the test set \(B\). Uniformity of the comparison permits taking the expectation. Applying this successively for each \(i\) replaces every cluster by \(F_i\), with the displayed multiplicative factors. In the common dyadic tree a child survives in the intersection exactly when every copy retains it; the product decisions are independent across tree edges. Thus \(\bigcap_i F_i\) has retention \(p^k=2^{-s}\). Apply the dyadic hitting law again, which holds for every positive capacity exponent, and cancel \(2^{js}\).
\end{proof}

\begin{theorem}
Fix \(k\ge2\) and \(0<a\le b<\infty\). Suppose all pairwise root distances lie in \([aR,bR]\), where \(R\ge2\). With \(q=\min\{k(d-4),d\}\) and
\(\ell(R)=\log(2+R)\) if \(k(d-4)=d\), and \(1\) otherwise,
\[
 \Pr\!\left(\bigcap_{i=1}^k C_i(x_i)\ne\varnothing\right)
 \asymp \frac{R^{q-k(d-2)}}{\ell(R)} .
\]
For \(k=2\) this gives \(R^{-4}\) when \(d=7\), \(R^{-4}/\log(2+R)\) when \(d=8\), and \(R^{4-d}\) when \(d\ge9\). For \(k\ge3\) and \(d\ge7\) it gives \(R^{d-k(d-2)}\).
\end{theorem}

\begin{proof}
For lattice cubes \(Q_l\) of integer side \(l\ge2\),
\[
 \operatorname{Cap}_s(Q_l)\asymp
 l^{\min(s,d)}/\ell(l).
\]
Here \(\ell(l)=1\) for \(s\ne d\) and \(\ell(l)=\log(2+l)\) for \(s=d\). A uniform measure gives the lower bound by counting lattice points in unit-width shells. For the upper bound at \(s<d\) the kernel is bounded below by a constant multiple of \(l^{-s}\); at \(s>d\) use the diagonal and Cauchy--Schwarz. At \(s=d\) take a containing dyadic cube of comparable side, partitioned at scales \(2^j\). Pointwise the kernel dominates a constant times the sum of \(2^{-jd}\) over scales at which both points are in the same dyadic subcube: any such scale is at least a constant times the points' separation. At each scale the sum of squared masses of subcubes is at least a constant times \((2^j/l)^d\) by Cauchy--Schwarz. The resulting energy is at least a constant times \(l^{-d}\log(2+l)\).

For a lower bound choose a cube of side comparable to a sufficiently small fixed multiple of \(R\), at distances comparable to \(R\) from all roots. The local theorem and the cube estimate apply. For the upper bound choose disjoint near-root regions of radius \(\delta R\) for some \(0<\delta<a/4\). Within one region, a dyadic shell at distance comparable to \(l\) from its root is covered by a bounded number of cubes of side a sufficiently small fixed multiple of \(l\). Apply the local theorem to the sites of the shell in each cube; distances to other roots are comparable to \(R\). Sites at bounded distance are handled directly by the two-point bound and independence. Summing shell contributions gives at most a constant times
\[
 R^{-(k-1)(d-2)}
   \sum_{\substack{l\le C R\\ l\ \mathrm{dyadic}}}
       \frac{l^{q-(d-2)}}{\ell(l)}
 \lesssim \frac{R^{q-k(d-2)}}{\ell(R)},
\]
since \(q>d-2\). This dyadic estimate follows by geometric summation, splitting at \(\sqrt R\) when \(\ell\) is logarithmic. The remaining sites within a ball of radius a large constant times \(R\) around the first root have distances comparable to \(R\) from all roots, and can be covered by a bounded number of cubes at the corresponding small multiple of scale \(R\). Outside that ball use dyadic shells at scale \(l\ge cR\): all root distances are comparable to \(l\), and the contributions sum to at most a constant times \(R^{q-k(d-2)}/\ell(R)\) since \(q-k(d-2)<0\). In each cover use the capacity of the full cube as an upper bound for the target subset. Bounded scales can be handled by adjusting the comparison constants, using the two-point bound for a one-site lower bound.
\end{proof}

\noindent\emph{Relation to earlier results.} The two-root order for \(d>8\) also follows from the Minkowski-sum estimate of Bai, Chen and Peres~\cite[Theorem~3.2]{bcp} using the one-cluster inputs, since \(d-8>0\) in that range. Their positive-exponent hypothesis does not give the seven-dimensional or critical eight-dimensional order by that substitution. The local replacement uses common-site intersections, not Minkowski sums.

\noindent AI tools used: ChatGPT.
\end{document}